\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\hypersetup{pdftitle={Laurent coefficients and binomial moments at discriminant minus sixteen},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}

\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}

\newcommand{\proofto}[1]{\hfill\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}
\allowdisplaybreaks[1]

\title[Laurent coefficients and binomial moments]{Laurent coefficients and binomial moments at discriminant \texorpdfstring{$-16$}{minus sixteen}}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'{c}}
\address{Independent researcher, Croatia}
\date{December 30, 2026}
\begin{document}
\begin{abstract}
We compare two sextic binomial sums at the bases $12^3$ and $66^3$ through the quartic sum at $648$. At primes congruent to three modulo four, all three constant terms vanish modulo the square of the prime. A Laurent expansion of the comparison at a ramified point determines the quadratic moment at $66^3$ to that precision. We deduce the cubic and three reciprocal moments. For split primes we give the corresponding deductions from the ordinary evaluations of Sun and Ye and the linear weights of Sun. Four further quartic examples illustrate the distinction between a reciprocal moment and its explicit evaluation.
\end{abstract}
\maketitle
\tableofcontents
\newcommand{\eps}{\varepsilon}
\newcommand{\cc}[1]{\left(\frac{#1}{p}\right)}
\section{Introduction}
An affine weight in a truncated hypergeometric sum often determines the second and third moments. The difficulty at a supersingular prime is that the usual formula divides by a sum that vanishes modulo $p$. We treat a case of this problem in Zhi-Hong Sun's Conjecture 2.8 of \cite{list}. At the singular modulus $66^3$ of discriminant $-16$, the second moment can be recovered from a different point of a rational correspondence. The same calculation gives the inert branches of Conjecture 2.8 in the earlier list \cite{early} and of its refinement \cite[Conjecture 5.8]{AIMS}.

\subsection{Notation}
Let $p$ be an odd prime and let $\Z_{(p)}=\{a/b:a,b\in\Z,\ p\nmid b\}$.
Write $\F_p=\Z/p\Z$ and $v_p$ for the rational valuation with $v_p(p)=1$
and $v_p(0)=+\infty$. A unit has valuation zero. We take congruences
after cancellation, using the inverse of the remaining denominator.
We use $\leg aq$ for the Legendre symbol with odd prime denominator $q$. For $d=4,6$, respectively, put
\[
 g_{4,k}=\frac{(4k)!}{k!^4},\qquad
 g_{6,k}=\frac{(6k)!}{(3k)!\,k!^3},\qquad
 N_4=256,\quad N_6=1728 .
\]
For an integer $b$ prime to $p$, let $h_k=g_{d,k}b^{-k}$ and use
\[
 (S,K,M,J)=\sum_{k=0}^{p-1} h_k (1,k,k^2,k^3),\qquad
 (C,C_2,V)=\sum_{k=0}^{p-1} h_k
 \left(\frac1{k+1},\frac1{(k+1)^2},\frac1{2k-1}\right).
\]
A superscript $-$ omits $k=p-1$. All three reciprocal sums are integral at the primes under consideration.
Indeed $v_p(g_{4,p-1})\ge2$ and $v_p(g_{6,p-1})\ge2$ for $p\ge5$ by counting
multiples of $p$ in the factorials. The only possible factor $p$ in $2k-1$
occurs at $k=(p+1)/2$, where $v_p(g_{d,k})\ge1$. For the quartic at $3$
one checks $g_{4,2}=2520$ directly.
At $d=6$, $b=66^3$, write $\delta=\cc{33}$ and use a hat for multiplication by $\delta$. For $p\equiv3\bmod4$ put
\[
 R=(2p+2-2^{p-1})\binom{(p-1)/2}{(p-3)/4}^{\!2}.
\]
This is Sun's $R_1(p)$ and is a unit since $2^{p-1}\equiv1\bmod p$.

\subsection{Main results}
\begin{introtheorem}[Sextic moments]\label{A}
Take $d=6$, $b=66^3$, $p>3$, $p\ne11$. If $p\equiv3\bmod4$ and $p>7$, then modulo $p^2$
\[
 \widehat M\equiv \frac{121R}{7938}+\frac{505p}{83349},
 \qquad
 \widehat J\equiv\frac{242R-9250p/21}{1750329}.
\]
If $p=x^2+4y^2\equiv1\bmod4$ with integers $x,y$, then modulo $p^3$
\begin{align*}
 \widehat M&\equiv\frac{1}{27783}\left(370x^2-\frac{1060}{3}p-\frac{25p^2}{6x^2}\right),\\
 \widehat J&\equiv\frac{1}{4084101}\left(\frac{21100}{9}x^2-\frac{1300}{9}p-\frac{485p^2}{4x^2}\right).
\end{align*}
\proofto{inert}\quad\proofto{ordinary}
\end{introtheorem}

\begin{introcorollary}[Reciprocal moments]\label{B}
Take $d=6$, $b=66^3$, $p>3$, $p\ne11$. If $p\equiv3\bmod4$, including $p=7$, then modulo $p^2$
\begin{align*}
 \widehat C&\equiv-\tfrac{363}{10}R-15p,&
 \widehat C_2&\equiv-\tfrac{8349}{25}R+(51-\delta)p,\\
 \widehat V&\equiv-\tfrac{2}{33}R+\tfrac{530}{3993}p.
\end{align*}
If $p=x^2+4y^2\equiv1\bmod4$ with integers $x,y$, then
\begin{align*}
 \widehat C&\equiv104y^2+2p-\delta p^2&&\pmod{p^3},\\
 \widehat C_2&\equiv488x^2-(295+\delta)p&&\pmod{p^2},\\
 \widehat V&\equiv-\frac{3716}{1089}x^2+\frac{18848}{11979}p+
                      \frac{1121p^2}{5324x^2}&&\pmod{p^3}.
\end{align*}
\proofto{recip}
\end{introcorollary}

Our quartic examples are deductions for Conjectures 2.28, 2.29, 2.34 and 2.38 of \cite{list}. We index the rows by the number following the decimal point. In a row let $p$ be a prime outside the excluded set $E$, and call it split or inert according as $\cc{-D}$ is $1$ or $-1$. The sign $\eps$ is specified for both cases.
\[
\begin{array}{c|rcrcc}
 i&b&E&D&\eps&r\\\hline
 28&-12288&\{2,3,7\}&1&(p/3)&3/28\\
 29&-1024&\{2,5\}&5&(-1/p)&3/20\\
 34&12^4&\{2,3,5\}&10&(-2/p)&1/10\\
 38&-82944&\{2,3,5,13\}&13&(-1/p)&23/260
\end{array}
\]
At a split prime take $f=1$ for $\eps=1$, $f=2$ for $\eps=-1$. Use the following representations with integers $x,y$, available by \cite[Theorems 1.10--1.12]{SY}.
\[
\begin{array}{c|l|c}
i&\text{representation}&L\\\hline
28&fp=x^2+9y^2&4x^2/f\\
29,38&fp=x^2+Dy^2&4x^2/f\\
34&p=fx^2+(10/f)y^2&4fx^2
\end{array}
\]
In each case $L$ is a unit. If $p\mid x$ the equation forces $p\mid y$ and then $p^2\mid fp$, which is impossible.

\begin{introcorollary}[Quartic specializations]\label{C}
Take $d=4$ and any row above with $p\notin E$. At a split prime the quadratic and cubic moments are given by
\[
 M\equiv\frac{\eps}{m}(aL+cp+e p^2/L),\qquad
 J\equiv\frac{\eps}{n}(a'L+c'p+e'p^2/L)\pmod{p^3},
\]
where
\[
\begin{array}{c|rrrr|rrrr}
 i&a&c&e&m&a'&c'&e'&n\\\hline
 28&27&-123&15&5488&-603&3&351&1075648\\
 29&3&-21&9&400&-3&-69&-69&8000\\
 34&71&-262&-22&12800&853&-306&-706&2048000\\
 38&1271&-5233&149&338000&-52151&38223&43631&439400000
\end{array}
\]
At an inert prime the corresponding relations with the full reciprocal moment are
\[
 M\equiv aC+c\eps p,\qquad J\equiv a'C+c'\eps p\pmod{p^2},
\]
with coefficients from the following separate table.
\[
\begin{array}{c|rrrr}
 i&a&c&a'&c'\\\hline
 28&3/1568&-3/2744&-9/153664&-1581/1075648\\
 29&3/160&-3/200&-9/1600&-129/8000\\
 34&-3/2560&1/1600&-9/409600&223/256000\\
 38&3/10400&-23/169000&-9/6760000&-81949/439400000
\end{array}
\]
\proofto{quartics}
\end{introcorollary}

\subsection{Prior results and scope}
Sun and Ye \cite{SY} evaluate the ordinary unweighted sums. Sun's product formula and shifts \cite[Section 2]{nov} give the ordinary reduction. In the inert case, Sun's moments at $648$ \cite[Theorem 3.9]{forms} and the interpolation at $12^3$ in \cite[Proposition 10.2]{prev} provide the local data. The latter evaluation uses Sun's work on moments at argument one \cite{SunI} as a point of comparison. The unweighted comparison at $648$ and $66^3$ appears in \cite[Theorem F]{three}. Li and Sun \cite[Corollaries 8.3 and 8.6]{Li} also obtain those values and the reciprocal evaluation at $66^3$ modulo $p$. Sun \cite[Eq.~(1.1)]{sx} proves the linear-weight congruence $63K+5S$ modulo $p^3$ after the quadratic twist, for both split and inert primes. Sun's linear evaluation and Li and Sun's unweighted and reciprocal evaluations have priority for those statements. The contribution at inert primes here is the quadratic and cubic moments modulo $p^2$ and the additional reciprocal digits, not the linear-weight formula.

The contribution here is to determine the next digit of the inert quadratic moment by retaining the constant term of a Laurent expansion. We adapt the inversion argument at discriminant $-12$ of \cite[Sections 3--5]{N7} to a point with a different ramification pattern. The ordinary formulas and the four quartic specializations are included as consequences of earlier work. In particular, our inert quartic formulas retain the sum $C$, precisely as in \cite{list}. They do not evaluate that sum to an extra digit.

\section{Proof strategy and dependencies}
The differential identity has two uses. Its quadratic term gives the split formulas by division, and its reduction modulo $p^2$ permits a change of variable before specializing at an inert prime. In that change of variable the relevant ratios have Laurent expansions even when their values at the centre would involve division by zero.

The linear weight at $648$ also follows from \cite[Theorem 9.7]{digit}. For the quartics we use the weighted sums recorded in \cite{nov}, including the formula of Zudilin at $-1024$, and the all-prime formulas in \cite{sw,s23}, crediting Sun for the earlier linear-weight evaluations. Our earlier reciprocal calculations \cite{fermat,six} supply the inert vanishing in the four rows. Dashed boxes in the diagram indicate external inputs, light boxes indicate intermediate steps, and shaded boxes indicate the main conclusions. Arrows point from premises to consequences. Both corollaries also use Lemma~\ref{diff} directly.

\begin{center}
\begin{tikzpicture}[font=\footnotesize,
 base/.style={draw,align=center,text width=38mm,minimum height=11mm,inner sep=3pt},
 ext/.style={base,dashed,draw=citeblue},res/.style={base,fill=black!6,thick},
 arr/.style={-{Stealth[length=1.8mm]},thin}]
\node[ext] (common) at (0,0) {Differential identities\\\cite{nov,prev,Li,N7}};
\node[base] (diff) at (0,-1.65) {Finite recurrences\\Lemma~\ref{diff}};
\node[base] (pull) at (-4.9,-1.65) {Pullback\\Lemma~\ref{pull}, \cite{N7}};
\node[base] (inv) at (-4.9,-3.3) {Inversion\\Proposition~\ref{inv}};
\node[ext] (inputs) at (-4.9,-4.95) {Local data\\\cite{forms,prev,three,digit}};
\node[base] (local) at (0,-4.95) {Inert comparison\\Section~\ref{inert}};
\node[ext] (ord) at (4.9,-3.3) {Split data\\\cite{SY,nov}};
\node[base] (split) at (4.9,-4.95) {Ordinary formula\\Section~\ref{ordinary}};
\node[res] (A) at (0,-6.65) {Theorem~\ref{A}\\Sextic moments};
\node[res] (B) at (-4.9,-6.65) {Corollary~\ref{B}\\Section~\ref{recip}};
\node[ext] (quad) at (4.9,-8.3) {Quartic inputs\\\cite{nov,sw,s23,fermat,six}};
\node[res] (C) at (4.9,-6.65) {Corollary~\ref{C}\\Section~\ref{quartics}};
\foreach \i/\j in {common/diff,diff/pull,pull/inv,inputs/local,diff/local,ord/split,local/A,A/B,split/C,quad/C}
 \draw[arr] (\i)--(\j);
\draw[arr] (inv.east)--++(.55,0) |- ([yshift=2mm]local.west);
\draw[arr] (diff.east)--++(.45,0) |- ([yshift=2mm]split.west);
\draw[arr] (split.south west)--(A.north east);

\end{tikzpicture}
\end{center}

\section{Finite identities}
The following calculation records the endpoints of the shifts used in \cite[Section 2]{nov} and \cite[Section 3]{prev}. See also \cite[Section 2]{Li} for the exact differential identity. Write $z=N_d/b$, $\sigma=(d-1)/d^2$, $a_k=g_{d,k}/N_d^k$, and regard $h_k=a_kz^k$ as a polynomial. Let $\theta=z\,d/dz$, so $K=\theta S$, $M=\theta K$ and $J=\theta M$.
\begin{lemma}\label{diff}
For $p>3$ the following hold coefficientwise:
\begin{align}
 (1-z)J&\equiv z\left(\tfrac32M+(\sigma+\tfrac12)K+\tfrac{\sigma}2S\right)\pmod{p^3},\label{J}\\
 (1-z)M&\equiv z\left(\tfrac12K+\sigma S-\tfrac{\sigma}2 C\right)\pmod{p^2},\label{M}\\
 (1-z)(2SM-K^2)-zSK-z\sigma S^2&\equiv-\sigma p^2z^p\pmod{p^3}.\label{prod}
\end{align}
\end{lemma}
\begin{proof}
Cancellation of factorials gives
\begin{equation}\label{ratio}
 (k+1)^3h_{k+1}=z(k+1/2)(k^2+k+\sigma)h_k.
\end{equation}
Summing for $0\le k<p$ gives the right side of \eqref{J} with the additional term $-p^3h_p$.

Here is the calculation with the change of indices spelled out. For $d=4$ the ratio of successive factorials leaves the three factors $4k+1,4k+2,4k+3$ and a multiplier $4$. Dividing by $256$ gives
$(k+1/4)(k+1/2)(k+3/4)$. For $d=6$ the factors $6k+2,6k+4,6k+6$ cancel against the three factors from $(3k+3)!/(3k)!$, leaving a multiplier $8$ and the factors $6k+1,6k+3,6k+5$. Division by $1728$ gives
$(k+1/6)(k+1/2)(k+5/6)$. In both cases the first and last factors multiply to $k^2+k+\sigma$.
In the shifted sum the index goes from $1$ to $p$, so that
\[
 J+p^3h_p
 =z\sum_{k=0}^{p-1}\bigl(k^3+\tfrac32 k^2+(\sigma+\tfrac12)k+
 \tfrac{\sigma}{2}\bigr)h_k .
\]
The discarded lower endpoint has weight zero. The term $zJ$ on the right accounts for $1-z$ on the left of \eqref{J}.

 After division by $k+1$ the factor on the right is
$k^2+k/2+\sigma-\sigma/(2(k+1))$, giving \eqref{M} with additional term $-p^2h_p$. The last summand in $C$ is integral since $p\mid g_{d,p-1}$ by the factorials.
For $L_0$ equal to the left side of \eqref{prod}, use $\theta(2SM-K^2)=2SJ$ and the exact form of \eqref{J}. This gives
\[
 \theta L_0=-2p^3a_pz^p S,\qquad
 L_0=-2p^3 a_p\sum_{k=0}^{p-1}\frac{a_k z^{p+k}}{p+k}.
\]
The constant term is zero.

To check the cancellation before integration, differentiate the three products in $L_0$ separately. With $U=2SM-K^2$ this yields
\[
 \theta L_0=-zU+2(1-z)SJ
 -z(SK+K^2+SM)-z\sigma(S^2+2SK).
\]
The shifted cubic identity replaces the second summand by
$z(3SM+(2\sigma+1)SK+\sigma S^2)-2p^3h_pS$.
The coefficients of $SM,K^2,SK,S^2$ all vanish, giving the derivative displayed above. As $\theta z^{p+k}=(p+k)z^{p+k}$, integration divides by exactly $p+k$.

 Only $k=0$ contributes modulo $p^3$. Lucas' theorem applied to the multinomial coefficients and Fermat's theorem give $a_p\equiv a_1=\sigma/2\bmod p$. This proves \eqref{prod}.
\end{proof}

\section{Inversion on the common parameter}
We give the argument for every $p>3$. This removes a residue restriction from the version of the inversion calculation used in \cite{N7}. We take formal expansions in the independent variable $H$ at zero.
Throughout this section put $h=(p-1)/2$, and take $k\ge0$ in all
power series. Define
\[
 X=1+256H,\quad Y=1+64H,\quad A=X/Y,\quad
 t=H/Y^2,\quad s=H/X^3,\quad D=H\,d/dH.
\]
Put $P_d(T)=\sum_{k<p}g_{d,k}T^k$, $F_d(T)=\sum_{k\ge0}g_{d,k}T^k$ and
\[
 Q=P_4(t),\qquad G=P_6(s),\qquad
 \iota(H)=1/(4096H).
\]
Thus $Q\circ\iota=Q$ and $A+A\circ\iota=5$ by direct substitution. A bar denotes reduction modulo $p$. For a nonzero function $f$, $D\log f=(Df)/f$.

\begin{lemma}\label{pull}
Let $u=\sqrt Q$, $v=A^{-1/4}\sqrt G$, choosing constant terms one at zero. Then
\[
 D^2u\equiv12t u,\qquad D^2v\equiv12t v\pmod{p^2},\qquad
 F_6(s)=\sqrt A\,F_4(t).
\]
Then $\overline G=\overline A^{-h}\overline Q$.
\end{lemma}
\begin{proof}
Write $f=\sqrt S$. The roots exist by successive comparison of coefficients, since $2$ is a unit. Substituting $2SM-K^2=4f^3\theta^2f$ into \eqref{prod} gives
\[
 (1-z)\theta^2f-z\theta f/2-z\sigma f/4\equiv0\pmod{p^2}.
\]
With $\rho=D\log z$ this becomes

\[
 D^2 f\equiv\tfrac12D\log\bigl(\rho^2/(1-z)\bigr)Df+
              \frac{\rho^2\sigma z}{4(1-z)}f .
\]
To see the coefficient of $Df$, first use $Df=\rho\theta f$ and
$D^2 f=\rho^2\theta^2f+(D\rho)\theta f$. On inserting the differential equation the coefficient is
\[
 \frac{D\rho}{\rho}+\frac{\rho z}{2(1-z)}
 =\tfrac12 D\log(\rho^2/(1-z)).
\]
All divisions here occur at the power series origin where $\rho$ and $1-z$ have constant term one.
For $z=256t$, $\rho=(1-64H)/Y$ and $\rho^2=1-z$, which gives the first asserted equation. For $z=1728s$, $\rho=(1-512H)/X$ and $1-z=(1-512H)^2Y/X^3$. Put $\beta=D\log A=192H/(XY)$. The equation for $\sqrt G$ has coefficients $\beta/2$ and $60H/(X^2Y)$. Substituting $\sqrt G=A^{1/4}v$ cancels the first derivative, leaving
\[
 \frac{60H}{X^2Y}-\frac{D\beta}{4}+\frac{\beta^2}{16}
 =\frac{60HY-48H(1-16384H^2)+2304H^2}{X^2Y^2}=12t.
\]
For the infinite series there is no endpoint, so the same equations are exact over $\Q$. The coefficient of $H^n$ for $n>0$ is determined by earlier ones after division by $n^2$. Equality at zero thus yields the infinite transformation.

For $n=jp+k$, $0\le k<p$, the multinomials with parts $(n,n,n,n)$ and $(3n,n,n,n)$ satisfy $g_{d,n}\equiv g_{d,j}g_{d,k}\bmod p$. For $d=4$ this is the usual digit separation if $4k<p$,
and both sides vanish if $4k\ge p$. For $d=6$ write $3k=bp+c$ with $0\le c<p$.
The sum of the units digits of $3n,n,n,n$ is $c+3k$. If $b>0$, then
$c+3k\ge p$, so both the large and the small multinomial have a carry.
If $b=0$ and $6k\ge p$ the same conclusion holds. In the remaining case
the units digits sum to $6k<p$, and the higher parts are precisely
$3j,j,j,j$. This proves the factorization even if those higher parts carry. Hence $F_d(T)\equiv P_d(T)F_d(T^p)$, and division of the infinite transformation by the same one at $H^p$ gives the last assertion.

For the precise exponent, reduce the identity $F_6(s)=\sqrt A F_4(t)$ and use $s^p=s(H^p)$, $t^p=t(H^p)$ in characteristic $p$. Thus
\[
 \overline G\;\overline{\sqrt A}^{\,p}\overline{F_4(t^p)}
 =\overline{\sqrt A}\;\overline Q\;\overline{F_4(t^p)}.
\]
The last series has constant term one, so it cancels. The exponent left on $\sqrt A$ is $1-p=-2h$. Since both sides after cancellation are rational, the identity of their expansions proves the rational identity.

\end{proof}

Rational congruences below are taken after clearing denominators with nonzero reduction. At an integral centre one may expand modulo $p^2$ in Laurent series. Indeed a denominator $b_0+p b_1$, where $b_0$ lifts the reduced polynomial and its first nonzero local coefficient is a unit, has inverse $b_0^{-1}-p b_1 b_0^{-2}$ at this precision.

\begin{proposition}\label{inv}
Let $T=A(Q/G)^2$. Then
\[
 T+T\circ\iota\equiv5\pmod{p^2}.
\]
\end{proposition}
\begin{proof}
Put $\Phi=(T-1)/(256-64T)$. Thus $A(\Phi)=T$, and by Lemma~\ref{pull}, $\bar T=\bar A^p$ and $\bar\Phi=H^p$. We record details of the pole bounds, since they allow us to use both residue classes modulo three.

\smallskip\noindent\emph{Bounds.}
For $0\le k<p$, the valuations are $\lfloor4k/p\rfloor$ and $\lfloor6k/p\rfloor-\lfloor3k/p\rfloor$. Here $6k\le6(p-1)<p^2$ even at $p=5$, so higher floors make no contribution.
For $k>h$ one has $4k>2p$ and $3k/p>3/2$. Writing $x=3k/p$,
$\lfloor2x\rfloor-\lfloor x\rfloor$ is at least $3-1=2$ if $x<2$
and at least $\lfloor x\rfloor\ge2$ otherwise. Define
\[
 B_4=\sum_{k=0}^h g_{4,k}H^kY^{h-2k},\qquad
 B_6=\sum_{k=0}^h g_{6,k}H^kX^{h-3k}.
\]
Then $B_4\equiv Y^hQ$, $B_6\equiv X^hG\bmod p^2$, so their common reduction $B$ is polynomial of degree $h$. Indeed only $k\le\lfloor p/4\rfloor$ survive in $B_4$, and $k=0$ supplies its leading term. Put
\[
 U=\overline{(\Phi-H^p)/p},\quad E=\overline{(B_6-B_4)/p},\quad
 C_0=256Y^p-64X^p .
\]
Since $\overline{C_0}=192$, expansion of $T\equiv A^p(1-2pE/B)$ in the definition of $\Phi$ gives
\[
 \Phi\equiv (X^p-Y^p)/C_0-pX^pY^pE/(96B)\pmod{p^2}.
\]
Here the derivative of the fractional linear expression is $192/(256-64T)^2$. The first term gives a polynomial correction to $H^p$ after division by $p$ and reduction. The poles of $E$ have orders at most $2h$ at $X=0$ and $h$ at $Y=0$. Thus $X^pY^p E$ is polynomial and all finite poles of $U$ have order at most $h$. At $Y=0$ the order of $Y^p E/B$ is at least $p-h-h=1$,
even if $B$ vanishes to order $h$. Here $X=-3$ is a unit and the first
term evaluates to $X^p/(-64X^p)=-1/64$. Thus the Laurent expansion
has no negative part at this precision and its constant term satisfies
\begin{equation}\label{fixed}
 \Phi(-1/64)\equiv-1/64\pmod{p^2}.
\end{equation}

At infinity consider instead
\[
 \Phi\equiv\frac{X^p B_4^2-Y^p B_6^2}
 {256Y^p B_6^2-64X^p B_4^2}.
\]
The leading terms $64^hH^h,256^hH^h$ of $B_4,B_6$ cancel the terms of degree $p+2h$ in the denominator, because $2h+1=p$. Its reduction is $192 B^2$ of degree $2h$. Subtracting $H^p$ therefore leaves numerator growth at most $H^{2p+2h-1}$. Division of that numerator by $p$ and reduction preserve this bound since all auxiliary denominators are powers of $X,Y$ with unit leading coefficients. Hence $U=O(H^{2p-1})$ at infinity. At zero the infinite transformation gives $T=1+O(H^p)$ by truncation. Thus $U=O(H^p)$ at zero.

\smallskip\noindent\emph{Logarithmic derivative.}
Put $W=vDu-uDv$. Lemma~\ref{pull} gives $DW\equiv0\bmod p^2$. Also $D\log T=4W/(uv)$ since $T=(u/v)^4$, so $W\equiv0\bmod p$. We have
\[
 Q\,\frac{D\log\Phi}{p}=
 4\,\frac Wp\,\frac uv\,\frac{T}{\Phi A'(\Phi)} ,
\]
where the prime denotes ordinary differentiation. Each factor on the right has derivative zero modulo $p$, by the formula for $DW$, by $D(u/v)=W/v^2$, and by the reductions of $T$ and $\Phi$. The rational function
\[
 \mathcal L=\overline{Q\,D\log\Phi/p}=\bar Q(1+DU/H^p)
\]
has zero derivative, as its expansion at zero does.

For the second equality, choose any integral lift $\widetilde U$ of $U$ and write $\Phi=H^p+p\widetilde U$ modulo $p^2$. Differentiation gives
\[
 D\Phi=p(H^p+D\widetilde U)\pmod{p^2}.
\]
In the quotient $(D\Phi/p)/\Phi$ we may now reduce both numerator and denominator modulo $p$. To pass from the vanishing derivative at zero to the rational identity, clear the nonzero denominator. A polynomial whose Laurent expansion is zero must be the zero polynomial.

 Every pole order must be divisible by $p$, by differentiating a leading Laurent term. At finite nonzero points other than $Y=0$ the order is at most $h+1$. At $Y=0$ only $\bar Q=B/Y^h$ can have a pole, of order at most $h$. At infinity $\bar Q$ is bounded and the order is at most $p-1$. At zero $DU=O(H^{p+1})$ in characteristic $p$. Thus $\mathcal L$ has no poles and equals its value one at zero.

\smallskip\noindent\emph{Commutation.}
For $\Psi=\iota\circ\Phi\circ\iota$ the two sign changes in logarithmic differentiation and $Q\circ\iota=Q$ give $QD\log\Psi\equiv p$. Also $\bar\Psi=H^p$. Subtracting the logarithmic derivatives gives $D\mathcal V=0$ for $\mathcal V=\overline{(\Psi-\Phi)/p}$. With $c=1/4096$ the expansion of $c/\Phi(c/H)$ reads
\[
 \mathcal V=\overline{(c^{1-p}-1)/p}\,H^p-H^{2p}U(c/H)/c-U(H).
\]
Thus all finite nonzero poles have order at most $h$, the value at zero is zero, and the growth at infinity is at most $H^{2p-1}$. The derivative criterion forces $\mathcal V$ to be a constant multiple of $H^p$.

Indeed near zero the term $H^{2p}U(c/H)$ has order at least $2p-(2p-1)=1$, and at infinity it grows at most like $H^p$ by the estimate at zero for $U$. At a nonzero finite pole of order $m$ the leading term of the derivative has a nonzero scalar factor $-m$ when $1\le m\le h$. Thus there is no such pole. What remains is a polynomial of degree at most $2p-1$ with vanishing constant term. Of the possible positive exponents only $p$ is divisible by $p$.

 By \eqref{fixed} it vanishes at the fixed point $-1/64$ of $\iota$. Therefore $\Phi$ commutes with $\iota$ modulo $p^2$. Applying $A$ and using $A+A\circ\iota=5$ proves the proposition.
\end{proof}
\section{The inert sextic calculation}\label{inert}
Throughout this section $p\equiv3\bmod4$, $p>7$, $p\ne11$. Put
\[
 H=(1+w)/8,\qquad F^*=F\circ\iota\quad\text{for functions of }H.
\]
The star will be used only for this substitution. With $a=11/3$ and $b_*=4/3$, the maps above give
\begin{align*}
 648t&=(1+w)(1+8w/9)^{-2},\\
 66^3s&=(1+w)(1+32w/33)^{-3},\\
 12^3s^*&=(1+w)^2(1+2w/3)^{-3},\\
 A/a&=(1+32w/33)/(1+8w/9),\\
 A^*/b_*&=(1+2w/3)/(1+8w/9).
\end{align*}
The third line has zero linear coefficient. This removes the need for second order data at $12^3$.

More explicitly, $\iota((1+w)/8)=1/(512(1+w))$. In $s^*$ the denominator $X^3$ becomes $\big((3+2w)/(2(1+w))\big)^3$, which cancels the reciprocal factor and leaves a square of $1+w$ in the numerator. Consequently
\[
 \log(12^3s^*)=2\log(1+w)-3\log(1+2w/3)
             =-w^2/3+10w^3/27+O(w^4).
\]
Every square of this logarithm starts in degree four. This is the reason a first moment controls the quadratic and cubic coefficients at that point.

\subsection{Coefficients at the two input points}
Write
\[
 Q=\sum_{i\ge0}q_i w^i,\quad U_*=\leg p3 G^*=\sum_{i\ge0}u_i w^i,\quad
 B_*=\delta G=\sum_{i\ge0}b_i w^i .
\]
For the quartic sum at $648$ the inputs are
\begin{equation}\label{qinputs}
 S\equiv0,\quad K\equiv-p/7,\quad M\equiv9R/98-9p/343\pmod{p^2},
 \qquad J\equiv216R/2401\pmod p.
\end{equation}
Indeed the first follows from \cite[Theorem F]{three}, also \cite[Corollary 8.3]{Li}. The second follows by subtracting $S$ from $7K+S\equiv-p$ in \cite[Theorem 9.7(1)]{digit}. Both remaining inputs are Sun's \cite[Theorem 3.9]{forms}.

 For the sextic sum at $12^3$, Sun \cite[proof of Theorem 4.5]{SunI} gives $S\equiv0\bmod p^2$ and \cite[Proposition 10.2]{prev} gives $(p/3)K\equiv R/12\bmod p^2$. The two reductions of the first moment in these references use different binomial normalizations. We use the latter one to avoid changing $R$.

For a series $Z(w)$ with $Z(0)=1$ write $\log Z=\ell_1w+\ell_2w^2+\ell_3w^3+O(w^4)$. Expanding $Z^k=\exp(k\log Z)$ shows that for the sums at the base $b$ in question,
\[
 P_d(Z/b)=S+\ell_1 K w+
 (\ell_2 K+\ell_1^2 M/2)w^2+
 (\ell_3 K+\ell_1\ell_2 M+\ell_1^3J/6)w^3+O(w^4).
\]
Only coefficients through degree three are used. For $Z=648t$ one has $\ell_1=-7/9$, $\ell_2=47/162$, and for $Z=12^3s^*$ the triple is $(0,-1/3,10/27)$. Therefore modulo $p^2$
\[
 q_0=u_0=u_1=0,\qquad q_1=p/9,\qquad
 q_2=-\frac{47p}{1134}+\frac{49}{162}
 \left(\frac{9R}{98}-\frac{9p}{343}\right)=\frac R{36}-\frac{4p}{81},
\]
\[
 u_2=-R/36,\qquad u_3=5R/162.
\]
Moreover, modulo $p$,
\[
 q_3\equiv-\frac{7}{9}\frac{47}{162}\frac{9R}{98}
   -\frac{343}{6\cdot729}\frac{216R}{2401}=-R/36 .
\]

\subsection{Polar and constant terms}
Work now in $(\Z/p^2\Z)((w))$, where coefficients of negative powers can be nonzero multiples of $p$. Since $u_2$ is a unit, the expansion of $Q/U_*$ starts at degree $-1$.

In detail $Q=w(q_1+q_2w+\cdots)$ and $U_*=w^2(u_2+u_3w+\cdots)$ in this coefficient ring. The equations from $Q=U_*(Q/U_*)$ in degrees one through three are
\[
 q_1=u_2\gamma_{-1},\quad
 q_2=u_2\gamma_0+u_3\gamma_{-1},\quad
 q_3=u_2\gamma_1+u_3\gamma_0+u_4\gamma_{-1}.
\]
Here the $\gamma_i$ denote the Laurent coefficients. For the constant term of the square it suffices to know $\gamma_1$ modulo $p$, because it will occur multiplied by $\gamma_{-1}$.

 Writing the coefficients of $w^{-1},1,w$ as $\gamma_{-1},\gamma_0,\gamma_1$, we have
\begin{align*}
 \gamma_{-1}&=q_1/u_2=-4p/R,\\
 \gamma_0&=q_2/u_2-\gamma_{-1}u_3/u_2
          =-1+16p/(9R)-40p/(9R)=-1-8p/(3R),\\
 \gamma_1&\equiv q_3/u_2-\gamma_0u_3/u_2
          \equiv1-10/9=-1/9\pmod p.
\end{align*}
In the last line the omitted term $\gamma_{-1}u_4/u_2$ vanishes modulo $p$. Because $Q^*=Q$, $T^*=A^*(Q/U_*)^2$. The square has no term at degree $-2$. Its term at degree $-1$ is $8p/R$, and its constant term is
\[
 \gamma_0^2+2\gamma_{-1}\gamma_1=1+\frac{16p}{3R}+\frac{8p}{9R}.
\]
In particular the linear coefficient of $Q/U_*$ matters even for this constant term. Since $A^*/b_*=1-2w/9+O(w^2)$, it follows that
\begin{equation}\label{Laur}
 T^*=b_*+\ell w^{-1}+c_0+O(w),\qquad
 \ell=\frac{32p}{3R},\qquad c_0=\frac{160p}{27R}.
\end{equation}

\subsection{Returning to the unramified point}
By Proposition~\ref{inv}, $T=a-(T^*-b_*)$. Put $\Delta=T^*-b_*$. As $\overline{T^*}=(\overline{A^*})^p$, the coefficients of $\Delta$ below degree $p$ are divisible by $p$. Also $\Delta$ has lowest possible degree $-1$. Thus $\Delta^2=O(w^{p-1})$ modulo $p^2$, the product of any two coefficients of degree below $p$ being zero. The ratio $B_*/Q$ has square $A/T$ and its reduction is $\delta\bar A^{-h}$, whose value at $w=0$ is $1$ since $\delta=\cc{11/3}$. Consequently
\[
 B_*/Q=\sqrt{A/a}\,(1+\Delta/(2a))+O(w^{p-1}).
\]
To justify both the choice of sign and the truncation, take $\sqrt{A/a}$
with constant term one and form $L=\sqrt{A/a}(1-\Delta/a)^{-1/2}$.
This series is well defined because any nonzero monomial in $\Delta^k$ for $k\ge2$ has at most one factor of degree below $p$ and hence order at least $(k-1)p-1$. Its binomial multiplier $\binom{2k}{k}/4^k$ has only powers of two
in the denominator. Hence $L^2=A/(a-\Delta)=A/T$. The reductions of
$L$ and $B_*/Q$ are ordinary power series in $\F_p[[w]]$ with constant
term one and the same square. Their sum has constant term two,
so the difference is zero. In the Laurent ring modulo $p^2$ the sum
is still invertible. Indeed, if $xy=1+pu$ is obtained by lifting an
inverse modulo $p$, then $xy(1-pu)=1$. Factoring the difference of
squares proves $L=B_*/Q$. The terms of degree at most two may therefore
be obtained by retaining just the first two powers $1,\Delta$ in $L$.

Let $\alpha=4/99$, so $\sqrt{A/a}=1+\alpha w+O(w^2)$. Multiplying by $Q$ gives $b_0=0$ since $q_0=\ell q_1=0$. All positive-degree terms of $\Delta$ of degree at most two are divisible by $p$ and multiply $q_0$ or $q_1$ in the coefficients under consideration. Thus
\begin{align*}
 b_1&=q_1+\frac{\ell q_2}{2a}
 =\frac p9+\frac{3}{22}\frac{32p}{3R}\frac R{36}=\frac{5p}{33},\\
 b_2&=q_2+\alpha q_1+
       \frac{\ell(q_3+\alpha q_2)+c_0q_2}{2a}\\
 &=\frac R{36}-\frac{4p}{81}+\frac{4p}{891}+
 \frac{3p}{22\cdot36}\left(\frac{32}{3}\left(-1+\frac4{99}\right)+\frac{160}{27}\right)
 =\frac R{36}-\frac{200p}{3267}.
\end{align*}
For $Z=66^3s$, put $\rho=-21/11$ and $\kappa=-1+3(32/33)^2$. These are $\ell_1$ and $2\ell_2$. The output at $66^3$ is therefore
\[
 \widehat S=0,\qquad
 \widehat K=b_1/\rho=-5p/63,\qquad
 \widehat M=(2b_2-\kappa\widehat K)/\rho^2
          =121R/7938+505p/83349.
\]
Here $z=8/1331$, so \eqref{J} gives
\[
 \widehat J=\frac8{1323}\left(
  \frac32\left(\frac{121R}{7938}+\frac{505p}{83349}\right)
  -\frac{23}{36}\frac{5p}{63}\right)
  =\frac{242R-9250p/21}{1750329}.
\]
This proves the inert part of Theorem~\ref{A}.

\section{The ordinary calculation}\label{ordinary}
Let $p>3$, $z$ and $1-z$ be units, and let $S$ be a unit. Set $\lambda=z/(1-z)$. Dividing \eqref{prod} by $(1-z)S$ and using $z^p\equiv z\bmod p$ gives
\[
 2M\equiv K^2/S+\lambda(K+\sigma S-\sigma p^2/S)\pmod{p^3}.
\]
Suppose $\eps\in\{1,-1\}$, $L$ is a unit and $r$ is integral at $p$, with
\begin{equation}\label{ord}
 S\equiv\eps(L-2p-p^2/L),\qquad K\equiv r(\eps p-S)\pmod{p^3}.
\end{equation}
Then $K^2/S\equiv r^2(S-2\eps p+p^2/S)$ and $p^2/S\equiv\eps p^2/L$. Let square brackets denote coefficient triples in the basis $\eps(L,p,p^2/L)$, used as a recipe for evaluating each expression. The preceding identities and \eqref{J} give
\begin{align}
 [S]&=(1,-2,-1),\qquad [K]=r(-1,3,1),\notag\\
 2[M]&=r^2(1,-4,0)+\lambda\bigl([K]+\sigma(1,-2,-2)\bigr),\label{row}\\
 [J]&=\lambda\bigl(3[M]/2+(\sigma+1/2)[K]+\sigma[S]/2\bigr).\notag
\end{align}
For the hatted sextic sums, \cite[Theorem 1.13]{SY} and \cite[Theorem 5.7]{nov} give \eqref{ord} with $\eps=1$, $L=4x^2$ and $r=5/63$. The linear weight uses $\cc{-33}=\delta$ since $p\equiv1\bmod4$. All denominators are units, even at $p=5$. With $\lambda=8/1323$, $\sigma=5/36$, \eqref{row} yields
\begin{align*}
 2[\widehat M]&=\frac{25}{3969}(1,-4,0)
 +\frac8{1323}\left(\frac5{63}(-1,3,1)+\frac5{36}(1,-2,-2)\right),\\
 [\widehat M]&=(185/55566,-1060/83349,-50/83349),\\
 [\widehat J]&=(5275/36756909,-1300/36756909,-485/4084101).
\end{align*}
Substitution of $L=4x^2$ proves the remaining part of Theorem~\ref{A}.
\section{Reciprocal consequences}\label{recip}
Assume $p>7$, $p\ne11$, $d=6$, $b=66^3$. We retain both endpoints in the shifts of \cite[Section 2]{nov}. Since $h_p\equiv z\sigma/2\bmod p$ and at $k=p-1$ the factor $(k+1/2)(k^2+k+\sigma)$ reduces to the unit $-\sigma/2$, \eqref{ratio} gives
\[
 h_{p-1}\equiv-p^3\pmod{p^4},\qquad C^-\equiv C+p^2\pmod{p^3}.
\]
The exceptional denominator in $V$ at $k=(p+1)/2$ cancels against $2k-1$ in the numerator of the ratio. Dividing \eqref{ratio} by $(k+1)^2$ and summing, and then using the exact second-moment relation, gives
\begin{align*}
 ph_p&=(z-1)K-zS/2+z(1/2+\sigma)C-z\sigma C_2/2,\\
 p^2 h_p&=(z-1)M+zK/2+z\sigma S-z\sigma C/2 .
\end{align*}
Set $B_k=4k^2h_k/(2k-1)$. Using $4k^2=(2k-1)(2k+1)+1$ gives
\[
 B_{k+1}-B_k=\left(2zk+\frac{2z\sigma}{k+1}-2k-1-\frac{1}{2k-1}\right)h_k .
\]
Here $B_p\equiv-2z\sigma p^2\bmod p^3$.

To keep track of the cancellations, the first of the two shifted sums uses
\[
 \frac{(k+1/2)(k^2+k+\sigma)}{(k+1)^2}
 =k-\tfrac12+\frac{1/2+\sigma}{k+1}
   -\frac{\sigma}{2(k+1)^2}.
\]
Solving the second sum for $C$ contributes the endpoint $-2p^2h_p/(z\sigma)$, congruent to $-p^2$ modulo $p^3$. Passing to $C^-$ removes it. Solving the first for $C_2$ instead contributes $-2ph_p/(z\sigma)\equiv-p\bmod p^2$. Finally summing the telescoping difference from zero to $p-1$ gives
\[
 V=2z\sigma C+2(z-1)K-S-B_p .
\]
Replacing $C$ by $C^- -p^2$ modulo $p^3$ produces $-2z\sigma p^2$, exactly canceled by $-B_p$. The three different endpoint contributions explain the different forms below.

 Thus
\begin{align}
 C^-&\equiv2S+K/\sigma-2M/(\sigma\lambda)\pmod{p^3},\label{atC}\\
 C_2&\equiv-2K/(\sigma\lambda)-S/\sigma+(2+1/\sigma)C^- -p\pmod{p^2},\label{atD}\\
 V&\equiv2z\sigma C^-+2(z-1)K-S\pmod{p^3}.\label{atV}
\end{align}
In the inert case \eqref{atC} gives, modulo $p^2$,
\[
 \widehat C\equiv-\frac{4p}{7}-\frac{11907}5
 \left(\frac{121R}{7938}+\frac{505p}{83349}\right)
 =-\frac{363R}{10}-15p.
\]
Using the next two lines and $\widehat K\equiv-5p/63$ gives
\[
 \widehat C_2\equiv189p+\tfrac{46}5\widehat C-\delta p,\qquad
 \widehat V\equiv\tfrac{20}{11979}\widehat C+\tfrac{210}{1331}p.
\]
Substitution gives the inert coefficients of Corollary~\ref{B}.

For split primes use \eqref{atC} and the triples of Section~\ref{ordinary}. With $L=4x^2$ they give
\[
 [\widehat C^-]=2[\widehat S]+\tfrac{36}5[\widehat K]
  -\tfrac{11907}5[\widehat M]=(-13/2,28,0).
\]
This coincides with \cite[Theorem 5.7]{nov} since $28p-26x^2=104y^2+2p$. In \eqref{atD} the first two coefficients are
\[
 -\tfrac{11907}5\cdot\tfrac5{63}(-1,3)-\tfrac{36}5(1,-2)
 +\tfrac{46}5(-13/2,28)=(122,-295).
\]
The hatted endpoint adds $-\delta p$. Finally \eqref{atV} gives
\[
 \begin{aligned}{}[\widehat V]&=\tfrac{20}{11979}(-13/2,28,0)
  -\tfrac{210}{1331}(-1,3,1)-(1,-2,-1)
 \\&=(-929/1089,18848/11979,1121/1331).\end{aligned}
\]
Using $\widehat C\equiv\widehat C^- -\delta p^2$ and replacing $L$ by $4x^2$ proves the split formulas.

At $p=5$ the endpoint argument need not hold since $5\mid\sigma$ in $\Z_{(5)}$. At $p=7$ the inert calculation has $7\mid63$. For both primes use $h_0=1$ and
\[
 h_k=h_{k-1}\frac{24(6k-5)(2k-1)(6k-1)}{66^3k^3}\qquad(1\le k<p).
\]
The triples $(\widehat C,\widehat C_2,\widehat V)$ are $(14,18,41)$ modulo $(125,25,125)$ at $5$, and $(24,22,23)$ modulo $49$ at $7$. They agree with $x=y=1$, $\delta=-1$ at $5$, and $R=-432$, $\delta=-1$ at $7$. This proves Corollary~\ref{B} and, by reducing the split formulas, also gives \cite[Conjecture 2.8]{early}.
\section{Quartic specializations}\label{quartics}
Here $z=256/b$, $\sigma=3/16$ and $r,\eps$ are the row entries in the introduction. For $p>3$ outside the indicated exclusions, $z$ and $1-z$ are units. The rational parameters and the sources of the ordinary data \eqref{ord} are
\[
\begin{array}{c|rrll}
 i& z &\lambda& S\ \text{in \cite{SY}} & K\ \text{in \cite{nov}}\\\hline
28&-1/48&-1/49&\text{Thm.\ 1.10}&\text{Thm.\ 4.5}\\
29&-1/4&-1/5&\text{Thm.\ 1.11},\ m=5&\text{Lemma 4.1}\\
34&1/81&1/80&\text{Thm.\ 1.12},\ m=5&\text{Thm.\ 6.6}\\
38&-1/324&-1/325&\text{Thm.\ 1.11},\ m=13&\text{Thm.\ 6.7}
\end{array}
\]
Row 28 splits for $p\equiv1,5\bmod12$, with signs $+1,-1$ respectively. In rows 29 and 38 the split condition is $\cc{-1}=\cc D$. The positive and negative signs therefore select $p=x^2+Dy^2$ and $2p=x^2+Dy^2$, respectively. In row 34 the split condition gives $\cc{-2}=\cc5$. The representations have opposite values of $\cc5$ since modulo five the leading coefficient is $1$ or $2$. In the inert case $\cc{-2}=-\cc5$.

The row operations in \eqref{row} are
\[
 (a,c,e)/m=\tfrac12\bigl(r^2+\lambda(\sigma-r),
 -4r^2+\lambda(3r-2\sigma),\lambda(r-2\sigma)\bigr),
\]
\[
 (a',c',e')/n=\lambda\bigl(3(a,c,e)/(2m)
   +11r(-1,3,1)/16+3(1,-2,-1)/32\bigr).
\]
For example row 34 gives $(71,-262,-22)/12800$ and then $(853,-306,-706)/2048000$. The table of Corollary~\ref{C} lists the outcomes for each pair $(r,\lambda)$. At $p=3$ only row 29 applies. Its terms $1,-24/1024,2520/1024^2$ give $(M,J)\equiv(21,3)\bmod27$, as in the table with $L=2$ and $\eps=-1$.

For inert primes we detail the two inputs used in each row,
\begin{equation}\label{inertk}
 S\equiv0,\qquad K\equiv r\eps p\pmod{p^2}.
\end{equation}
\begin{itemize}
\item For row 28, \cite[Section 5.2]{fermat} gives $S=K=0$ and $M\ne0$ modulo $p$ away from $7,11,23$. There the second derivative is the product of $9\sqrt3/49$, a power of $\sqrt3/24$, and the square of $(-1)^l(2l+1)\binom{2l}{l}4^{-l}$ for $2l+1=\lfloor p/6\rfloor$. All factors are nonzero. Reducing \eqref{prod} modulo $p^2$ leaves $2(1-z)SM\equiv0$, so $S\equiv0\bmod p^2$. Theorem 4.5 of \cite{nov} now gives $K$ since $28$ is a unit. The prime $7$ is excluded. At $11$ and $23$, direct summation gives $(S,K)\equiv(0,55)\bmod121$ and $(0,92)\bmod529$, respectively.
\item For rows 29 and 34, \cite[Section 7]{fermat} gives both assertions for $p>5$, the range of all relevant inert primes. The linear weights also follow from \cite[Lemma 4.1]{nov} and \cite[Eq.~(1), first row]{sw}, respectively.
\item For row 38, \cite[Section 8, proof of Theorem C, row 42]{six} gives $S\equiv0\bmod p^2$ except possibly at $5,23$, and $5$ is excluded. Theorem J of \cite{s23} at multiplier one gives $260K+23S\equiv23\eps p\bmod p^3$ for $p\ge5$. At $23$ the direct values $S\equiv K\equiv0\bmod529$ suffice.
\end{itemize}
The finite exceptions can be checked starting with $h_0=1$ by multiplying successively by $4(4k-3)(4k-2)(4k-1)/(bk^3)$ for $1\le k<p$.
Substituting \eqref{inertk} in \eqref{M} and \eqref{J} gives
\[
 (a,c)=(-3\lambda/32,r\lambda/2),\qquad
 (a',c')=\lambda\bigl(3(a,c)/2+(0,11r/16)\bigr).
\]
These are the entries in the inert table, with the sign in row 34 converted as above. This completes Corollary~\ref{C}.
\section{Scope and limitations}
At $p=19$ the hatted sextic pair is $(14,90)$ and the reciprocal triple is $(336,131,88)$ modulo $361$. The second digit in the quadratic moment depends on both terms of \eqref{Laur}. The argument does not determine its third digit at inert primes.

\section{Code and reproducibility}
The public computational supplement is archived at Zenodo, \href{https://doi.org/10.5281/zenodo.25798198}{doi:10.5281/zenodo.25798198} \cite{repro}. The scripts and recorded outputs for this article are in \path{II_Laurent_D16/}. The finite computations are supplementary and do not certify the general proofs.

The accompanying \texttt{verify.py} uses only the Python standard library. Run \texttt{python3 verify.py} with assertions enabled. An exact integer run with Python 3.12.16 through $1000$ covered $80$ split and $85$ inert sextic primes, including the separate reciprocal calculation at $7$. The quartic counts for rows 28, 29, 34 and 38 were $165,166,165,164$. Numerators are formed as integers and multiples of the prime in denominators are cancelled before reduction. The extended run through $1400$ covered $109$ split and $110$ inert sextic
primes. As a check that does not require division by the truncated periods,
\path{inversion.py} uses python-flint to clear denominators in
$Q^2(A(G^*)^2+A^*G^2)-5G^2(G^*)^2$. All coefficients vanish modulo $p^2$
for the $45$ primes from $5$ through $211$. This includes $244$ pairs
of a prime and a nonzero centre where the rational parameters are defined
but at least one sextic sum vanishes modulo $p$. Replacing $5$ by $5+p$
fails at every tested prime. A separate CUDA check using \texttt{gpu/residues.cu} on an NVIDIA GeForce RTX 3050 tested both inert sextic moments at the $104$ eligible primes through $1303$. All $208$ comparisons agreed, as did a CPU replay. These finite tests are independent of the general argument.

\section*{Provenance statement}
OpenAI's ChatGPT and Codex assisted substantially with mathematical exploration, development of arguments, literature search, drafting and computational checks. This manuscript combines human-written and AI-generated text. Some parts have been checked and understood by the authors. Independent human review of the complete proof and formal verification remain pending.


\clearpage
\begin{thebibliography}{99}\raggedright
\bibitem{list} Z.-H. Sun, \emph{New conjectures involving binomial coefficients and Ap\'ery-like numbers}, \href{https://arxiv.org/abs/2111.04538v2}{arXiv:2111.04538v2} (2021).
\bibitem{early} Z.-H. Sun, \emph{Conjectures on congruences involving binomial coefficients and Ap\'ery-like numbers}, \href{https://arxiv.org/abs/2007.12042v4}{arXiv:2007.12042v4} (2020).
\bibitem{AIMS} Z.-H. Sun, \emph{Supercongruences involving Ap\'ery-like numbers and binomial coefficients}, AIMS Math. \textbf{7} (2022), 2729--2781. \href{https://doi.org/10.3934/math.2022153}{doi:10.3934/math.2022153}.
\bibitem{SY} Z.-H. Sun and D. Ye, \emph{Supercongruences via Beukers' method}, \href{https://arxiv.org/abs/2408.09776v4}{arXiv:2408.09776v4} (2024). Theorem numbering as in this version. Journal version in Results Math. \textbf{80} (2025), article 143, \href{https://doi.org/10.1007/s00025-025-02451-0}{doi:10.1007/s00025-025-02451-0}.
\bibitem{nov} Z.-H. Sun, \emph{Congruences involving the products of three binomial coefficients II}, \href{https://arxiv.org/abs/2611.16834v2}{arXiv:2611.16834v2} (2026).
\bibitem{forms} Z.-H. Sun, \emph{Congruences concerning binomial coefficients and binary quadratic forms}, \href{https://arxiv.org/abs/2210.17255v4}{arXiv:2210.17255v4} (2022).
\bibitem{prev} S. Pineda Montoya and V. Men\dj u\v{s}i\'{c}, \emph{Reciprocal moments and third digits of binomial periods at CM parameters}, \href{https://hexagonmath.org/2612.10914v1}{Hexagon 2612.10914v1} (2026).
\bibitem{SunI} Z.-H. Sun, \emph{Congruences for sums involving products of three binomial coefficients}, \href{https://arxiv.org/abs/2202.05077v2}{arXiv:2202.05077v2} (2022).
\bibitem{three} S. Pineda Montoya and V. Men\dj u\v{s}i\'{c}, \emph{Transfer matrices, midpoint supercongruences and weighted sums for Ap\'ery-like sequences}, \href{https://hexagonmath.org/2612.09033v1}{Hexagon 2612.09033v1} (2026).
\bibitem{Li} Y.-T. Li and Z.-H. Sun, \emph{Supercongruences and local splitting of hypergeometric truncations}, \href{https://hexagonmath.org/2612.11271v1}{Hexagon 2612.11271v1} (2026).
\bibitem{sx} Z.-H. Sun, \emph{Ramanujan-type supercongruences involving $\binom{2k}k\binom{3k}k\binom{6k}{3k}$}, \href{https://hexagonmath.org/2612.10570v1}{Hexagon 2612.10570v1} (2026).
\bibitem{N7} S. Pineda Montoya and V. Men\dj u\v{s}i\'{c}, \emph{Two weighted sextic congruences at discriminant $-12$}, \href{https://hexagonmath.org/2612.11829v1}{Hexagon 2612.11829v1} (2026).
\bibitem{digit} S. Pineda Montoya, \emph{Stationary digit transfer for factorial ratios and supercongruences at double Hasse roots}, \href{https://hexagonmath.org/2612.00906v1}{Hexagon 2612.00906v1} (2026).
\bibitem{sw} Z.-H. Sun, \emph{Ramanujan-type supercongruences involving $\binom{2k}k^2\binom{4k}{2k}$}, \href{https://hexagonmath.org/2612.10579v1}{Hexagon 2612.10579v1} (2026).
\bibitem{s23} S. Pineda Montoya and V. Men\dj u\v{s}i\'{c}, \emph{Sun's Conjecture 23 via quartic transfer and logarithms of torsion values}, \href{https://hexagonmath.org/2612.09975v1}{Hexagon 2612.09975v1} (2026).
\bibitem{fermat} S. Pineda Montoya and V. Men\dj u\v{s}i\'{c}, \emph{Fermat determinants and reciprocal moments of quartic binomial sums}, \href{https://hexagonmath.org/2612.11286v1}{Hexagon 2612.11286v1} (2026).
\bibitem{six} S. Pineda Montoya and V. Men\dj u\v{s}i\'{c}, \emph{Reciprocal moments at six CM parameters and the last term of a truncated period}, \href{https://hexagonmath.org/2612.11289v1}{Hexagon 2612.11289v1} (2026).
\bibitem{repro} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c,  \emph{Reproducibility materials for seven papers on binomial periods and supercongruences}, Zenodo (2026), \href{https://doi.org/10.5281/zenodo.25798198}{doi:10.5281/zenodo.25798198}.
\end{thebibliography}
\end{document}